\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=0.85in,vmargin=0.75in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,57,110}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=linkblue]{hyperref}
\usepackage{url}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F_2}
\newcommand{\U}{\mathcal U}
\newcommand{\A}{\mathcal A}
\newcommand{\Pp}{\mathcal P}
\newcommand{\cost}{\operatorname{cost}_2}

\title{Superpolynomial Table-Cost Lower Bounds for Boolean PIR Designs}
\author{Runsen WANG\thanks{Email: \texttt{wangrs2025@shanghaitech.edu.cn}. ORCID: \href{https://orcid.org/0009-0007-2867-3898}{0009-0007-2867-3898}.}\\[3pt]
\small School of Information Science and Technology, ShanghaiTech University}
\date{December 14, 2026}
\hypersetup{pdftitle={Superpolynomial Table-Cost Lower Bounds for Boolean PIR Designs},pdfauthor={Runsen WANG}}
\begin{document}
\maketitle
\begin{abstract}
In Ragavan's algebraic framework for two-server private information retrieval (PIR), Boolean designs are specified by query and answer dictionaries and an identity involving two additively related masks. We prove that such designs cannot have polynomial table cost. For each fixed integer $k\geq1$, we give a constant $M_k$ such that, in every design on $w\geq M_k$ positions, at least $\binom{w}{k+1}/\binom{M_k}{k+1}$ distinct $(k+1)$-subsets are contained in the query or answer sets. This implies a superpolynomial lower bound on the total binary table cost, even allowing different coefficient functions at the two mask addresses. The main ingredient is a simultaneous partition lemma for low-degree Boolean polynomials. It allows the two mask addresses to be held constant on their respective subcubes while maintaining the prescribed difference between them. Summing over these subcubes gives a parity obstruction, which we apply to coordinate restrictions of the design. The lower bound is specific to the design framework; it does not rule out polylogarithmic communication for general two-server PIR.
\end{abstract}

\section{Introduction}
Ragavan~\cite{ragavan} obtains two-server PIR for an $N$-bit database with communication $2^{O((\log\log N)^2)}$. The construction uses Boolean polynomials with two families of sets, the query and answer dictionaries, on $w$ positions, where $w$ can be taken to be of order $\log N$. Each dictionary determines the size of an explicit table. The first open question in Section~12 of~\cite{ragavan} asks whether two-server PIR admits polylogarithmic communication, and more specifically whether designs of polynomial table cost exist for every $w$.

We rule out polynomial-cost designs. The proof works for a somewhat more general identity in which the two mask addresses may use different coefficient functions.

Write $[w]=\{1,\ldots,w\}$ and $x^a=\prod_{i\in a}x_i$, with $x^\varnothing=1$. All Boolean polynomials are viewed as functions over $\F$, in their unique multilinear representation. Let $\U,\A\subseteq 2^{[w]}$ be arbitrary families of query and answer sets, and let $E=\F^{\U}$ be the mask space, with one coordinate for each original query set. Define
\[
 \delta_{\U}(x)=(x^u)_{u\in\U},\qquad
 \cost(\mathcal B)=\sum_{b\in\mathcal B}2^{|b|}.
\]
We study the identity
\begin{equation}\label{eq:identity}
 \sum_{a\in\A}x^a\bigl(L_a(y)+R_a(y+\delta_{\U}(x))\bigr)
       =x^{[w]}\quad(x\in\F^w,\ y\in E),
\end{equation}
where $L_a,R_a:E\to\F$ are arbitrary functions. In particular, they need not be linear or of bounded degree in the mask variables. If the two sides have different answer dictionaries, we take their union and set the missing coefficient functions to zero.

For an integer $s\geq1$, define the $s$-shadow of a family $\mathcal B$ by
\[
 \partial_s\mathcal B=\{d\subseteq[w]: |d|=s,\ d\subseteq b
                           \text{ for some }b\in\mathcal B\}.
\]
We define the threshold used in the theorem recursively. For $t\geq1$ and positive integers $b_1,\ldots,b_r$, define $H_t$ by
\begin{align*}
 H_t(b_1)&=b_1, & H_1(b_1,\ldots,b_r)&=\sum_{j=1}^r b_j,\\
 H_t(b_1,\ldots,b_r)&=p+H_{t-1}(\underbrace{b_r,\ldots,b_r}_{2^p}),
 & p&=H_t(b_1,\ldots,b_{r-1})\quad(t,r>1).
\end{align*}
The recursion terminates by induction on $(t,r)$ in lexicographic order. In particular, $H_t$ is at least the maximum of its width arguments. Put $M_k=H_k(k+1,k+1)$.

\begin{theorem}[Shadow and table-cost bound]\label{thm:main}
For every integer $k\geq1$, every $w\geq M_k$, and every solution of~\eqref{eq:identity},
\begin{equation}\label{eq:bound}
 \cost(\U)+\cost(\A)\ \geq\ |\partial_{k+1}(\U\cup\A)|
 \ \geq\ \frac{\binom{w}{k+1}}{\binom{M_k}{k+1}}
 \ \geq\ \left(\frac{w}{M_k}\right)^{k+1}.
\end{equation}
Consequently, for every fixed real $P>0$, the ratio of the total table cost to $w^P$ tends to infinity as $w\to\infty$, uniformly over all solutions of~\eqref{eq:identity}.
\end{theorem}
The parameter $k$ is chosen for the proof, independently of $w$. In particular, there is no assumption that the original query sets or answer sets have size at most $k$. In fact, the lower bound already holds for a single layer of the downward closure of the two dictionaries, with each subset counted only once.

\begingroup
\newtheorem*{ringremark}{Remark}
\begin{ringremark}[Commutative rings]
Over any nonzero commutative ring $R$ with identity, bound~\eqref{eq:bound} holds with the same $M_k$ if~\eqref{eq:identity}, with unchanged monomial shifts and controls and $L_a,R_a:R^{\U}\to R$, is required for all $x\in\{0_R,1_R\}^w$ and $y\in R^{\U}$. In~\eqref{eq:mixed-old} use $(A_i^0(u))_I-(A_i^0(z))_I$ as the coefficient and leave~\eqref{eq:mixed-last} unchanged. The old coefficients sum over $i<r$ to $u^I-z^I$, the potentially varying term $z=u$ has coefficient zero, and degree bounds are unchanged. On the restricted face split the shift as $U+V$ (constant in $U$) and take $Y=T-V(x)$, $Z=T+U(x)$ for fixed $T\in R^{\U}$. The signed Boolean difference, with weights $(-1_R)^{m-\operatorname{wt}(x)}$ on the $m$-face, cancels low-degree terms along unused free coordinates of each cell and returns $1_R$ on the full monomial. Counting is unchanged; no division or cancellation of nonzero factors in $R$ is needed, so zero divisors are allowed. This bounds explicit table entries, not compressed representations or general PIR communication, and asserts no uniform-mask protocol over infinite rings. The existing Lean verification covers only $\F$.
\end{ringremark}
\endgroup

\section{The parity argument}\label{sec:idea}
A coordinate subcube of dimension $b$ is obtained by fixing all but $b$ coordinates of a Boolean cube. If a Boolean polynomial $g$ has degree less than $b$, then its sum over any such subcube is zero in $\F$: after fixing the other coordinates, every monomial misses at least one free coordinate, and the two choices of that coordinate cancel.

Consider the identity
\begin{equation}\label{eq:generic}
 L(x,y)+R(x,y+\phi(x))=\prod_{j=1}^m x_j
\end{equation}
for $x\in\F^m$ and $y\in E$, where $E$ is a finite binary vector space. Suppose that for each fixed $y$, the degrees in $x$ of $L(x,y)$ and $R(x,y)$ are strictly less than $b$ and $c$, respectively. We seek two partitions $\Pp_1$ and $\Pp_2$ of $\F^m$ into subcubes of dimensions $b$ and $c$, and a decomposition $\phi=U+V$ such that $V$ is constant on each cell of $\Pp_1$ and $U$ is constant on each cell of $\Pp_2$.

For any fixed $h\in E$, use at each $x$ the two addresses
\begin{equation}\label{eq:coupling}
 Y(x)=h+V(x),\qquad Z(x)=h+U(x).
\end{equation}
The addresses obey the required relation $Z(x)=Y(x)+\phi(x)$. On each cell of $\Pp_1$, the left address $Y$ is fixed, so the sum of $L(x,Y(x))$ over the cell vanishes. Similarly, on each cell of $\Pp_2$, the right address $Z$ is fixed and the sum of $R(x,Z(x))$ vanishes. Summing over the entire cube, using the corresponding partition for each term, gives zero on the left of~\eqref{eq:generic}. The right side sums to one, since it is nonzero only at the all-one point. Thus the identity is impossible whenever such partitions and a decomposition exist.

The challenge is to obtain the decomposition simultaneously for every coordinate of $\phi$. Two disjoint blocks of free coordinates suffice for affine shifts, but mixed monomials across the blocks prevent this simple construction from extending to higher degrees. The next lemma overcomes this difficulty by allowing the free coordinates of a subcube to depend on the values of coordinates outside it.

\section{Simultaneous subcube partitions}
For $t,m\geq1$, let $v_t(x)$ be the vector whose entries are all squarefree monomials $x^I$ with $1\leq |I|\leq t$ on $\F^m$. Although the application needs only two partitions, the induction uses an arbitrary finite number of them.

\begin{lemma}[Simultaneous splitting]\label{lem:split}
Let $t\geq1$, let $b_1,\ldots,b_r$ be positive integers, and set $m=H_t(b_1,\ldots,b_r)$. There are partitions $\Pp_1,\ldots,\Pp_r$ of $\F^m$, each $\Pp_j$ consisting of coordinate subcubes of dimension $b_j$, and vector functions $A_1,\ldots,A_r$ with the same coordinates as $v_t$, such that
\begin{enumerate}
 \item $\sum_{j=1}^r A_j(x)=v_t(x)$ for every $x$;
 \item whenever $i\ne j$, $A_i$ is constant on each cell of $\Pp_j$;
 \item for each monomial index $I$, the component $(A_j)_I$ has Boolean degree at most $|I|$ and vanishes at the origin.
\end{enumerate}
In particular, every $A_j$ is a linear map applied to $v_t$.
\end{lemma}
\begin{proof}
We proceed by lexicographic induction on $(t,r)$. For $r=1$ use the entire cube as the only cell and set $A_1=v_t$. For $t=1$, divide the coordinates into disjoint blocks of sizes $b_j$. Partition $\Pp_j$ by fixing the coordinates outside block $j$, and take $A_j$ to be the projection retaining precisely the coordinate monomials of that block. These choices have all three properties.

For $t,r>1$, put
\[
 p=H_t(b_1,\ldots,b_{r-1}),\qquad
 q=H_{t-1}(\underbrace{b_r,\ldots,b_r}_{2^p}),\qquad m=p+q.
\]
Write a point as $(u,x)\in\F^p\times\F^q$. On the old cube $\F^p$, let $A_i^0$ and $\Pp_i^0$ ($i<r$) be the inductive functions and partitions for degree $t$. On the new cube $\F^q$, use the degree-$t-1$ construction with $2^p$ colors indexed by $z\in\F^p$; denote its functions and partitions by $D_z$ and $\mathcal Q_z$. In particular, for every nonempty $J$ with $|J|\leq t-1$,
\begin{equation}\label{eq:D}
 \sum_{z\in\F^p}(D_z(x))_J=x^J.
\end{equation}
Define the cells of $\Pp_i$ for $i<r$ to be $C\times\{x\}$, for $C\in\Pp_i^0$ and $x\in\F^q$. For the last color, take all cells $\{u\}\times C$ with $C\in\mathcal Q_u$. Each is a coordinate subcube of the prescribed dimension. The first $r-1$ partitions cover the cube slice by slice at fixed $x$, and the last partition does so at fixed $u$.

We specify the components of $A_i$ for all monomials of total degree at most $t$. For a monomial $u^I$ involving only the old coordinates, use the components $(A_i^0)_I$ for $i<r$ and zero for $i=r$. For a monomial $x^J$ involving only the new coordinates, assign it to $A_r$ and set the other components to zero. All three properties hold for these monomials.

For a mixed monomial $u^Ix^J$, with $I,J$ nonempty and $|I|+|J|\leq t$, define
\begin{align}
 (A_i(u,x))_{I,J}
   &=\sum_{z\in\F^p}\bigl((A_i^0(u))_I+(A_i^0(z))_I\bigr)
                                (D_z(x))_J, && i<r,\label{eq:mixed-old}\\
 (A_r(u,x))_{I,J}
   &=\sum_{z\in\F^p}z^I(D_z(x))_J.\label{eq:mixed-last}
\end{align}
The lower-degree functions have the required component $J$ because $|J|\leq t-1$. Summing~\eqref{eq:mixed-old} over $i<r$ and using the old splitting identity gives
\[
 \sum_z(u^I+z^I)(D_z(x))_J
    =u^Ix^J+\sum_z z^I(D_z(x))_J.
\]
Adding~\eqref{eq:mixed-last} cancels the second sum in characteristic two. This establishes property 1.

For $j<r$, a cell of $\Pp_j$ fixes $x$. Every old function $A_i^0$, $i\ne j$, is constant on the corresponding old cell; hence~\eqref{eq:mixed-old} is constant there for $i\ne j$, and~\eqref{eq:mixed-last} is independent of $u$. For $j=r$, a cell fixes $u$ and varies $x$ in a cell of $\mathcal Q_u$. All $D_z$ with $z\ne u$ are constant on that cell. The only possibly changing term in~\eqref{eq:mixed-old} is indexed by $z=u$, but its coefficient is exactly
\[
 (A_i^0(u))_I+(A_i^0(u))_I=0.
\]
Thus even the one lower color that may vary contributes nothing to the old functions on this cell. This verifies property 2.

Finally, each factor involving $u$ in~\eqref{eq:mixed-old} has degree at most $|I|$ by induction, and each factor involving $x$ has degree at most $|J|$. Consequently each product, and hence the sum, has total degree at most $|I|+|J|$. In~\eqref{eq:mixed-last} the coefficients $z^I$ are constants, so the degree is at most $|J|$. Both mixed formulas vanish when $(u,x)=(0,0)$ because $(D_z(0))_J=0$. The pure cases also satisfy property 3. The induction is complete.
\end{proof}

The lemma also has a useful linear-algebraic interpretation. For each $j$, let $S_j$ be the span of all $v_t(x)+v_t(x')$ with $x,x'$ in the same cell of $\Pp_j$. By property 3 write $A_i=T_i v_t$ for a linear map $T_i$. On $S_j$, property 2 gives $T_i=0$ if $i\ne j$, and property 1 gives $T_j=\mathrm{id}$. Applying $T_i$ to any relation $\sum_j s_j=0$ with $s_j\in S_j$ proves $s_i=0$; thus the sum of these variation spaces is direct.

\begin{corollary}[Parity obstruction]\label{cor:parity}
Let $k,b,c\geq1$ and $m=H_k(b,c)$. Suppose $\phi:\F^m\to E$ has all coordinates of degree at most $k$, and $L,R:\F^m\times E\to\F$ have degrees in their first argument at most $b-1,c-1$, respectively, for every fixed second argument. Then~\eqref{eq:generic} cannot hold for all $(x,y)$.
\end{corollary}
\begin{proof}
There are a constant $e\in E$ and a linear map $T$ such that $\phi(x)=e+Tv_k(x)$. Apply Lemma~\ref{lem:split} with two colors of widths $b,c$, and set $U=e+TA_1$, $V=TA_2$. Then $\phi=U+V$, $V$ is constant on cells of $\Pp_1$, and $U$ is constant on cells of $\Pp_2$. Substituting~\eqref{eq:coupling} in~\eqref{eq:generic} and applying the separate parity cancellations of Section~\ref{sec:idea} gives $0=1$.
\end{proof}
The coupling uses only addresses in the original space $E$. If $h$ is uniform in $E$, then for each fixed $x$ the pair $(Y(x),Z(x))$ has exactly the prescribed distribution $(y,y+\phi(x))$ with $y$ uniform. Only the dependence between tests at different points is changed.

\section{Proof of the cost lower bound}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $k$, put $s=k+1$ and $m=M_k$, and let $D=\partial_s(\U\cup\A)$. We first show that every $m$-element subset $B\subseteq[w]$ contains a member of $D$.

If not, choose such a $B$ containing no member of $D$. For every $d\in\U\cup\A$, we have $|d\cap B|\leq k$; otherwise an $s$-subset of $d\cap B$ would belong to $D$. Restrict~\eqref{eq:identity} to the face obtained by setting all coordinates outside $B$ to one. Write $z\in\F^B$ for the remaining coordinates. The identity becomes
\begin{equation}\label{eq:restricted}
 \sum_{a\in\A} z^{a\cap B}
  \bigl(L_a(y)+R_a(y+\phi_B(z))\bigr)=z^B,
 \qquad \phi_B(z)=(z^{u\cap B})_{u\in\U}.
\end{equation}
The mask still ranges over the original space $E=\F^{\U}$, and the coefficient functions are unchanged. In particular, two query sets with the same intersection with $B$ retain separate mask coordinates: the shifts agree, but the mask coordinates remain independent. An empty intersection simply gives a constant shift coordinate.

Every coordinate of $\phi_B$ has degree at most $k$. For fixed $y$, both functions
\[
 L(z,y)=\sum_{a\in\A}z^{a\cap B}L_a(y),\qquad
 R(z,y)=\sum_{a\in\A}z^{a\cap B}R_a(y)
\]
have degree at most $k$. Relabeling $B$ by $[m]$, Corollary~\ref{cor:parity} with $b=c=k+1$ contradicts~\eqref{eq:restricted}. Thus the covering property holds.

Count pairs $(d,B)$ with $d\in D$, $B\in\binom{[w]}{m}$ and $d\subseteq B$. Every $B$ occurs at least once and each $d$ occurs exactly $\binom{w-s}{m-s}$ times. Since $w\geq m\geq s$, this gives
\[
 |D|\geq\frac{\binom{w}{m}}{\binom{w-s}{m-s}}
       =\frac{\binom{w}{s}}{\binom{m}{s}}
       =\prod_{i=0}^{s-1}\frac{w-i}{m-i}\geq (w/m)^s.
\]
The last inequality follows from $w\geq m$ in each factor. On the other hand, summing over the two dictionaries, and allowing a subset to be counted more than once, gives
\[
 |D|\leq \sum_{u\in\U}\binom{|u|}{s}+\sum_{a\in\A}\binom{|a|}{s}
        \leq \cost(\U)+\cost(\A).
\]
For any fixed $P>0$, choose $k$ so that $k+1>P$. The threshold $m$ is now a constant independent of $w$ and of the dictionaries. For $w\geq m$, dividing the last bound in~\eqref{eq:bound} by $w^P$ gives a lower bound $w^{k+1-P}/m^{k+1}$ tending to infinity. This proves the uniform assertion.
\end{proof}

\section{Consequences for Boolean PIR designs}\label{sec:ragavan}
We now apply Theorem~\ref{thm:main} to Ragavan's original definition. In Definition~4.1 of~\cite{ragavan}, a design on $[w]$ is a Boolean polynomial $F(\lambda,y)$ in selector variables $\lambda_i$ and table variables $y_u$ for $u\subseteq[w]$. Its query dictionary $\U(F)$ consists of the indices $u$ of table variables appearing in its multilinear terms. Its answer dictionary $\A(F)$ consists of the selector supports of those terms. Thus it can be written
\[
 F(\lambda,y)=\sum_{a\in\A(F)}\lambda^a f_a(y|_{\U(F)}),
\]
where the coefficient functions depend only on the indicated mask coordinates. The defining identity is
\[
 F(\lambda,y+\delta(\lambda))+F(\lambda,y)=\lambda^{[w]},
 \qquad \delta(\lambda)_u=\lambda^u,
\]
for every selector and full table vector. Every vector in $\F^{\U(F)}$ extends to a full vector, and $F$ at either address is independent of the additional coordinates. Therefore this identity reduces exactly to~\eqref{eq:identity} with $\U=\U(F)$, $\A=\A(F)$ and $L_a=R_a=f_a$. The same interpretation is present in the pinned Lean definitions \texttt{querySets}, \texttt{answerSets}, \texttt{shift}, \texttt{diff} and \texttt{IsDesign} in~\cite{ragavanlean}.

\begin{corollary}[No polynomial-cost designs]\label{cor:ragavan}
For every fixed $k\geq1$ and $w\geq M_k$, every design $F$ on $[w]$ in the sense of Ragavan~\cite[Definition~4.1]{ragavan} satisfies
\[
 \cost(\U(F))+\cost(\A(F))\geq
 \frac{\binom{w}{k+1}}{\binom{M_k}{k+1}}.
\]
In particular there is no sequence of such designs on arbitrarily large $w$ with total cost $w^{O(1)}$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:main} with the dictionaries and coefficient functions just described.
\end{proof}
In Theorem~4.5 of~\cite{ragavan}, the binary explicit-table scheme sends $\cost(\U^*)$ bits to each server and receives $\cost(\A^*)$ bits from each, with $\U^*\supseteq\U(F)$ and $\A^*\supseteq\A(F)$. The total communication is twice the sum of these costs. Since enlarging either dictionary cannot decrease its cost, the corollary also bounds the communication of this explicit-table scheme. With $N=2^w$, polylogarithmic communication in $N$ would require polynomial cost in $w$, which is impossible. This does not give a lower bound for a compressed representation of the tables or for arbitrary PIR protocols.

For example, $M_1=4$ and $M_2=27$, so the case $k=2$ already gives a cubic lower bound. However, the thresholds grow very rapidly with $k$. The result does not establish $\log(\cost(\U)+\cost(\A))=\Omega((\log w)^2)$, and is consistent with the quasi-polynomial upper bounds of~\cite{ragavan}. The maximum of the query-set and answer-set size caps must tend to infinity, but neither cap must do so individually, as the designs $F=y_{[w]}$ and $F=\lambda^{[w]}y_\varnothing$ show.

\begin{remark}[Approximate identities]
If~\eqref{eq:identity} is required only with high probability over a uniform mask at each selector, the same shadow bound holds whenever the worst-selector error is strictly below $2^{-M_k}$. Indeed, if an $M_k$-set $B$ contains no member of the shadow, then for every $h$ in~\eqref{eq:coupling} the identity must fail at one or more of the $2^{M_k}$ points of the corresponding face. Taking expectation over uniform $h$, each tested pair has the prescribed uniform translated law. The sum of the per-point error probabilities is at least one. Thus any family of these identities with worst-selector error tending to zero also has superpolynomial table cost. No assertion about arbitrary joint query distributions follows from this remark.
\end{remark}

\section{Related work}
\paragraph{Lower bounds for designs.} Ragavan's Theorem~11.9, via Theorem~4.5, yields a cost lower bound $\Omega(w^2/\log w)$; this comparison is explicitly made in his Section~12. Proposition~4.9(2) instead gives $w\leq d k_q+T$ for query cap $k_q$, answer cap $T$ and table degree $d$. Since $d$ is not bounded in general, this inequality does not rule out polynomial-cost designs. Theorem~5.9 addresses a replacement of one term with the same difference: part~1 imposes disjoint rows of query sets and at most one entry per row in each replacement term, and part~2 shows a gap obstruction under its specified row hypotheses. Our theorem imposes no such termwise or row condition and no bound on $d$. It concerns the union of dictionaries across all terms. 

\paragraph{Other PIR identities and lower bounds.} The recent construction of Ball, Podolskii and Prior~\cite[Theorems~11 and 22]{bpp} also uses an algebraic decoding identity, with a uniformly distributed prefix and a correction controlled by the seed. Its two-server construction uses a prefix map that depends on the seed and a correction weighted by part of that prefix; it is not presented as the common-mask, target-monomial translation identity~\eqref{eq:identity}. Our lower bound does not apply directly to that construction. The $\Omega(N^{1/3})$ bound of Razborov and Yekhanin~\cite{ry} assumes a bilinear group-based protocol, with reconstruction by a dot product of the two answers. Those hypotheses are different from the identity here. Theorem~5.3 of Applebaum, Ishai and Shechter~\cite{ais} characterizes field-agnostic two-server arithmetic PIR using pairs of distributions on matrices whose rows jointly span the desired unit vector, with short arithmetic descriptions over sufficiently large fields. It does not impose a Boolean monomial translation on the queries or the explicit dictionary cost of our theorem.

\paragraph{Subcube partitions.} Filmus et al.~\cite[Section~2.2, Theorems~2.8--2.9 and Lemma~2.12]{filmus} use parity in constructions of individual irreducible subcube partitions. Here, parity is used to annihilate the two contributions to the design identity on separate partitions. The essential additional property in Lemma~\ref{lem:split} is a common decomposition of the low-degree monomial vector whose cross-color variations vanish; this property does not follow merely from the existence of homogeneous subcube partitions.

\section*{Proof verification and reproducibility}
The research files accompanying this work are available in a \href{https://github.com/FanShuwi/arithmetic-pir-research/tree/b6ab6f438c30333d93135388bf344ce129eebcad/checkpoints/pir-tensor-transfer-round}{fixed revision of the GitHub repository}~\cite{record}. They include the original proof, Lean code and its build log, and a Python checker with its output.

The Lean theorem \texttt{ManyCells.design\_lower}, in \texttt{Partition.lean}, establishes the existence of a finite threshold for each fixed degree and proves the shadow and cost inequalities in cross-multiplied form. The recorded axiom report lists only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The Lean proof does not establish the explicit recurrence for $M_k$ used here or formalize the reduction from Ragavan's definition. It was not recompiled during the independent review.

All seven tests in \texttt{fibres\_check.py} passed when rerun during the review. The checker constructs the partitions and recovers the splitting maps by binary elimination on cell differences, independently of formulas~\eqref{eq:mixed-old}--\eqref{eq:mixed-last}. It then checks parity after grouping points by their actual mask addresses. The tests include a three-color degree-two instance with 2,048 points and an asymmetric two-color degree-three instance with 2,048 points and 231 monomial coordinates.

\section*{Use of AI}
GPT-6.3 Astra obtained the main mathematical result and developed its original proof, including the simultaneous subcube partition lemma. A separate GPT-6.3 Astra run independently checked the proof, examined the related literature, and reran the Python checker. AI was also used in preparing and editing this manuscript.


\begin{thebibliography}{9}\small
\bibitem{ragavan} S. Ragavan. \emph{Doubly-Efficient 2-Server PIR with Quasi-Polylogarithmic Communication}. Hexagon 2612.01006, version 2, December 2026. \url{https://hexagonmath.org/pdf/2612.01006v2}.
\bibitem{ragavanlean} S. Ragavan. \emph{DesignPIR}, Lean formalization, commit \texttt{0e627460f1e86a8e00265892c238e3de821da0ce}, \texttt{DesignPIR/Defs/Designs.lean}. \href{https://github.com/sragavan99/design-pir-quasipolylog/blob/0e627460f1e86a8e00265892c238e3de821da0ce/DesignPIR/Defs/Designs.lean}{Pinned source}.
\bibitem{bpp} M. Ball, V. Podolskii and M. Prior. \emph{Quasipolynomial-size Private Simultaneous Messages, Improved PIR and LDC}. arXiv:2612.15483, December 2026. \url{https://arxiv.org/abs/2612.15483}.
\bibitem{ry} A. Razborov and S. Yekhanin. \emph{An Omega($n^{1/3}$) Lower Bound for Bilinear Group Based Private Information Retrieval}. ECCC TR06-050, 2006. \url{https://eccc.weizmann.ac.il/report/2006/050/}.
\bibitem{ais} B. Applebaum, Y. Ishai and S. Shechter. \emph{On Arithmetic Private Information Retrieval: Why Code-Based PIR (Usually) Fails}. Cryptology ePrint Archive, Report 2026/1224, 2026. \url{https://eprint.iacr.org/2026/1224}; \href{https://opencryptology.org/2026/1224}{accessible mirror}.
\bibitem{filmus} Y. Filmus, E. Hirsch, S. Kurz, F. Ihringer, A. Riazanov, A. Smal and M. Vinyals. \emph{Irreducible Subcube Partitions}. Electronic Journal of Combinatorics, 30(3), P3.29, 2023. \url{https://arxiv.org/abs/2212.14685}.
\bibitem{record} R. Wang. \emph{FIBRES: A simultaneous partition for any fixed number of layers of Boolean products}. Research checkpoint, 2026. GitHub: \href{https://github.com/FanShuwi/arithmetic-pir-research/tree/b6ab6f438c30333d93135388bf344ce129eebcad/checkpoints/pir-tensor-transfer-round}{\texttt{FanShuwi/arithmetic-pir-research}}, commit \texttt{b6ab6f438c30333d93135388bf344ce129eebcad}. \href{https://github.com/FanShuwi/arithmetic-pir-research/blob/b6ab6f438c30333d93135388bf344ce129eebcad/checkpoints/pir-tensor-transfer-round/FIBRES.md}{Original proof (\texttt{FIBRES.md})}.
\end{thebibliography}
\end{document}